\documentclass[11pt]{amsart}
\usepackage[hmargin=1.08in,vmargin=1in]{geometry}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,lmodern,booktabs,microtype,xcolor,xurl}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Sharp Solid-Angle Ratios for Simplicial Cones},pdfauthor={C. M. Hong}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\ep}{\varepsilon}
\newcommand{\tm}[1]{\texttt{#1}}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\tr}{\mathsf T}
\title[Sharp solid-angle ratios]{Sharp Solid-Angle Ratios for Simplicial Cones}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\subjclass[2020]{Primary 52A40, Secondary 51M16, 51M25, 68V20}
\keywords{Solid angles, simplicial cones, Gram matrices, spherical geometry, Lean}
\date{27 December 2026}\thanks{Zenodo DOI \href{https://doi.org/10.5281/zenodo.25693413}{10.5281/zenodo.25693413}}
\begin{document}
\begin{abstract}
We determine the sharp solid-angle ratio for two simplicial cones whose unit-column matrices have equal absolute determinants and agree in all but one generator angle. Assume the unchanged angles are at most $\pi/2$. If the varying angle is at most $\beta$, $0<\beta<\pi$, the supremum is
\[
 \max\{\sec(\beta/2),\,\beta/(\pi-\beta)\}\quad(n=3),
 \qquad\beta/\sin\beta\quad(n\ge4).
\]
The two branches cross at $120^\circ$. The constant increases strictly from dimension three to four for every cap. For $m$ distinct decreases of generator angles in the nonobtuse range, we prove a sharp product comparison. Its upper bound can be approached under equality of determinants if and only if the changed pairs are disjoint and $n\ge2m+2$. This holds for prescribed changes and for a common cap, even if all unchanged angles must be acute. The proofs are formalized in Lean~4 from spherical surface measure.
\end{abstract}
\maketitle

\section{The extremal problem}
Let $V$ be an invertible real $n\times n$ matrix. Write $\omega(V)$ for the fraction of the unit sphere in the open cone $V(0,\infty)^n$. Including the boundary leaves this fraction unchanged. Write $\Delta(V)=|\det V|$. Unless stated otherwise the columns have unit length, so their Gram matrix $G=V^{\mathsf T}V$ records their pairwise angles. Throughout, \emph{acute} refers to angles between generators. Put
\[
 L(x)=x/\sin x,\qquad 0<x<\pi,\qquad L(0)=1.
\]
We compare two labelled sets of rays whose Gram matrices differ in just one symmetric pair of entries. Write $V_x,V_y$ for the two matrices of generators, where the changing angle is $x$ or $y$ and $0<y<x<\pi$. All unchanged off-diagonal Gram entries are assumed nonnegative.

\begin{thm}\label{th:main}
For every such pair,
\begin{equation}\label{eq:one}
 1< \frac{\omega(V_x)/\Delta(V_x)}{\omega(V_y)/\Delta(V_y)}
 \le\frac{L(x)}{L(y)}.
\end{equation}
For every $n\ge4$ and every fixed $0<y<x<\pi$, the right side is the supremum when $\Delta(V_x)=\Delta(V_y)$. The same supremum holds if all unchanged off-diagonal entries must be strictly positive.
\end{thm}

\begin{cor}\label{cor:main}
Let $n\ge4$ and $0<\beta<\pi$. For equal absolute determinants and $0<y<x\le\beta$, the sharp supremum of the solid-angle ratio is $L(\beta)$. The same holds with $x<\beta$ and all unchanged angles acute.
\end{cor}

The common determinant may vary. Section~\ref{sec:three} extends the nonobtuse comparison in \cite{hong} to every cap.
\newpage
\begin{thm}\label{three}
Let $V_x,V_y$ be unit-column bases in dimension three with equal absolute determinants. Suppose two generator angles agree and have nonnegative cosines. If the third angles satisfy $0<y<x\le\beta<\pi$, then
\[
 \sup\frac{\omega(V_x)}{\omega(V_y)}=K(\beta)=
 \begin{cases}
 \sec(\beta/2), & 0<\beta\le2\pi/3,\\
 \beta/(\pi-\beta),&2\pi/3\le\beta<\pi.
 \end{cases}
\]
The supremum is unchanged if $x<\beta$ and both common angles are acute. For every cap, $K(\beta)<L(\beta)$.
\end{thm}
\begin{center}
\small
\begin{tabular}{@{}ccc@{}}
\toprule
Cap & Dimension three & Dimensions four and above\\ \midrule
$90^\circ$ & $\sqrt 2$ & $\pi/2$\\
$120^\circ$ & $2$ & $4\pi/(3\sqrt3)$\\
$135^\circ$ & $3$ & $3\pi/(2\sqrt2)$\\
$150^\circ$ & $5$ & $5\pi/3$\\
\bottomrule
\end{tabular}
\end{center}

For several changes the obstruction is different. To approach the product bound each changed pair needs two generators of its own. All pairs can share the same two auxiliary generators to balance the determinants. Section~\ref{sec:multi} proves that these two extra generators are necessary.

\section{A sector integral}
For $G$ positive definite let
\begin{equation}\label{eq:integral}
 I(G)=\int_{(0,\infty)^n}\exp(-z^{\mathsf T}Gz)\,dz,\qquad
 \omega(V)=\pi^{-n/2}\Delta(V) I(G).
\end{equation}
The identity follows by integrating the radial density $\pi^{-n/2}e^{-\|w\|^2}$ over the cone and substituting $w=Vz$. It also applies to nonunit columns. For related integral and series representations see \cite{hw,nguyen,ribando,sch}. Our comparison uses a common parametrization of two plane sectors.

Write $Q_x(u,v)=u^2+v^2+2uv\cos x$ and define
\[
 f_x(t)=\frac{\sin(tx)}{\sin x},\qquad
 (u,v)=\big(r f_x(1-t),r f_x(t)\big),\quad r>0,\quad 0<t<1.
\]
Indeed $u(1,0)+v(\cos x,\sin x)=r(\cos(tx),\sin(tx))$. Thus the map is one-to-one and onto the positive quadrant, $Q_x=r^2$, and its Jacobian determinant is $rL(x)$. The factor $L(x)$ measures the area distortion in the coefficient plane.

\begin{lem}\label{lem:sector}
For fixed $0<t<1$ the coefficient $f_x(t)$ is strictly increasing in $x$ on $(0,\pi)$. If $H(E,u,v)$ is nonincreasing in each of its last two arguments, and the displayed integrands are integrable, then
\begin{equation}\label{eq:kernel}
 \frac{1}{L(x)}\int_{(0,\infty)^2} H(Q_x(u,v),u,v)\,du\,dv
\end{equation}
is nonincreasing in $x$.
\end{lem}
\begin{proof}
Multiplying the derivative of $f_x(t)$ by $\sin^2 x$ gives
\[
 g(x)=t\cos(tx)\sin x-\sin(tx)\cos x .
\]
We have $g(0)=0$ and $g'(x)=(1-t^2)\sin(tx)\sin x>0$. In the sector coordinates, \eqref{eq:kernel} integrates $rH(r^2,r f_x(1-t),r f_x(t))$ over the fixed strip. The claim follows pointwise.
\end{proof}

\begin{proof}[Proof of the inequalities in Theorem~\ref{th:main}]
Hold all coefficients except those of the changing pair fixed. For those two coefficients the integrand in \eqref{eq:integral} has the form
\[
 H(Q_x,u,v)=\exp\{-Q_x(u,v)-Au-Bv-C\},
\]
where $A,B\ge0$ by the sign assumption and $C\ge0$. The slice is integrable since $Q_x\ge (1-|\cos x|)(u^2+v^2)$. Apply Lemma~\ref{lem:sector} and integrate over the remaining coefficients. This gives $I(G_x)/L(x)\le I(G_y)/L(y)$. For the lower comparison, $Q_x<Q_y$ on the open quadrant. The integrand is strictly larger there for $x$, so $I(G_x)>I(G_y)$. This is the entrywise observation of Nguyen \cite[p.~14]{nguyen} with strictness retained. Equation~\eqref{eq:integral} finishes the proof.
\end{proof}

\section{Sharpness under equality of determinants}\label{sec:sharp}
The sector comparison becomes exact when the varying rays are orthogonal to the auxiliary rays. The determinants would then be proportional to $\sin x$ and $\sin y$. To keep them equal we use two almost parallel auxiliary rays. Their span remains a plane, so the projections of the varying rays can have a negative scalar product even when each ray makes acute angles with both auxiliary rays.

\begin{proof}[Proof of sharpness in Theorem~\ref{th:main}]
Put $\mu=(\cos x+\cos y)/2$ and $\delta=(\cos y-\cos x)/2>0$. For $\ep>0$ choose $h,a$ and $\tau$ by
\begin{equation}\label{eq:frame}
 (h,a,\tau)=
 \begin{cases}
 (0,\sqrt{\mu},1),&\mu>0,\\
 (3\ep,\sqrt{9\ep^2-\mu},-1),&\mu\le0 .
 \end{cases}
\end{equation}
The second case occurs exactly when $x+y\ge\pi$. In this case take $18\ep^2<1+\cos x$, possible since $x<\pi$. In either case $h^2+\tau a^2=\mu$. Define
\[
 b=\sqrt{1-h^2-a^2},\qquad d=\delta/b,\qquad \ell=\sqrt{b^2-d^2}.
\]
Indeed, $1-h^2-a^2-\delta$ is $1-\cos y$ in the first case and $1+\cos x-18\ep^2$ in the second. Both are positive, so $0<d<b$, $\ell>0$ and $0<a<1$.

For $n=4$ take the columns of
\begin{equation}\label{eq:mat}
 M_\sigma(\ep)=
 \begin{pmatrix}
 1&1&h&h\\
 \ep&2\ep&a&\tau a\\
 0&0&b&\sigma d\\
 0&0&0&\ell
 \end{pmatrix},\qquad \sigma\in\{-1,1\}.
\end{equation}
In dimension $n=4+k$ append the $k$ columns $e_1+\ep e_2+e_j$, $5\le j\le n$, extending the original four by zeroes. Each determinant is $\ep b\ell>0$. Columns three and four are unit vectors with inner product $\mu+\sigma\delta$, hence $\cos x$ or $\cos y$. Their products with the auxiliary columns are $h+j\ep a$ and $h+j\ep\tau a$ for $j=1,2$. Even when $\tau=-1$ these are at least $\ep(3-2a)>0$. All auxiliary products are positive. Only the prescribed entry and its transpose depend on the sign. Normalizing the auxiliary columns multiplies both determinants by the same positive factor and preserves the cones.

Denote the coefficients of the first four columns by $z,w,u,v$ and those of the extra columns by $q_j$. Put $Z=z+w+\sum_j q_j$ and $T=Z+w$. In the original unnormalized columns the squared norm for $\theta=x$ or $y$ is
\begin{equation}\label{eq:energy}
 Z^2+\ep^2T^2+\sum_j q_j^2+Q_\theta(u,v)
 +2\big[hZ(u+v)+\ep Ta(u+\tau v)\big].
\end{equation}
The bracket is nonnegative. For $\tau=-1$ the coefficient of $v$ is $\ep(3Z-Ta)>0$ since $T\le2Z$. The bracket tends to zero at fixed coefficients. On the positive orthant $Z^2\ge z^2+w^2$ and
$Q_\theta\ge\min(1,1+\cos\theta)(u^2+v^2)$. Thus an integrable Gaussian dominates the integrand for each fixed $\theta<\pi$. Dominated convergence gives the limiting integral
\[
 \int \exp\big\{-Z^2-\textstyle\sum_j q_j^2-Q_\theta(u,v)\big\}
 \,dz\,dw\,du\,dv\,dq
\]
over the positive orthant. The sector substitution evaluates the $u,v$ factor as $L(\theta)/2$. The remaining factor is finite, positive and independent of $\theta$. Cancelling the common determinant before passing to the limit gives
\begin{equation}\label{eq:lim}
 \lim_{\ep\downarrow0}\frac{\omega(M_{-1}(\ep))}{\omega(M_{1}(\ep))}
    =\frac{L(x)}{L(y)} .
\end{equation}
The limiting matrices are singular. Both individual angles tend to zero, while their ratio has the positive limit in \eqref{eq:lim}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main}]
Strict concavity of sine on $[0,\pi]$ gives strict increase of $L$, with $L(0+)=1$. Thus $L(x)/L(y)<L(\beta)$. Choose $x<\beta$ sufficiently close to $\beta$, then $y>0$ sufficiently small with $y<x$, then $\ep$ sufficiently small in \eqref{eq:lim}. This gives ratios arbitrarily close to $L(\beta)$.
\end{proof}

\smallskip\noindent\textbf{Two examples.}
If $x+y=\pi$, then $\sin x=\sin y$ and the supremum is $x/y$. For two obtuse angles, say $x=5\pi/6$ and $y=2\pi/3$, it is $5\sqrt3/4$. Both statements hold with all unchanged angles acute.

\section{Changing several angles}\label{sec:multi}
Write $\theta_{ij}(V)$ for the angle between columns $i,j$ and $J(V)=\omega(V)/\Delta(V)$. The set $E$ of changed unordered pairs is a graph on the column labels. A matching is a set of edges with no common endpoint.

\begin{thm}\label{th:prod}
Suppose $0<\theta_{ij}(W)\le\theta_{ij}(V)\le\pi/2$ for all $i<j$. Write $x_p=\theta_{ij}(V)$ and $y_p=\theta_{ij}(W)$ on each changed pair $p=\{i,j\}\in E$. If $m=|E|\ge1$, then
\begin{equation}\label{eq:prod}
 1<\frac{J(V)}{J(W)}
 \le \prod_{p\in E}\frac{L(x_p)}{L(y_p)} .
\end{equation}
Impose $\Delta(V)=\Delta(W)$. For prescribed $0<y_p<x_p\le\pi/2$, the upper bound is approachable if and only if $E$ is a matching and $n\ge 2m+2$. The same criterion holds for approaching $L(\beta)^m$ under a common cap $x_p\le\beta\le\pi/2$, $\beta>0$. Both conclusions persist when every unchanged angle must be acute.
\end{thm}

\begin{proof}
Change the entries one pair at a time. Every intermediate matrix $G$ is symmetric with nonnegative entries and unit diagonal. On the positive orthant $z^\tr Gz\ge\|z\|^2$, so $I(G)$ is finite, positive and continuous in these entries by dominated convergence. This works even if $G$ is indefinite. Apply the slice comparison at each step and multiply. The lower inequality is strict by pointwise comparison.

\subhead{Equality in one step}
For $0<y<x\le\pi/2$, equality in the upper comparison holds exactly when both endpoints of the changed pair have zero entries against every other index. Indeed a positive cross entry makes $A$ or $B$ strictly positive on every open slice. Strict increase of both sector coefficients in Lemma~\ref{lem:sector} gives strict inequality after integration. When the cross entries vanish the sector separates and contributes $L(x)/2$. This criterion extends to $y=0$ by continuity. For strictness first change $x$ to $x/2$ and then pass to zero in the second step.

\subhead{Why fewer dimensions cannot suffice}
Take any sequence approaching the upper bound. If the graph varies, pass to a fixed graph along a subsequence. Both Gram matrices converge along a further subsequence by compactness. In the cap problem each $x_p$ must tend to $\beta$ and each $y_p$ to zero, since $L$ is strictly increasing and every factor is at most $L(\beta)$. For prescribed changes the angles are fixed.

In the limiting chain every step must attain its own upper bound. If two edges shared a vertex, the later step would see the earlier positive final cosine as a cross entry. Hence the edges are disjoint. The equality criterion leaves $m$ isolated two-by-two blocks and a common block $H$ on the remaining indices. Equality of the limiting Gram determinants now reads
\[
 \det H\left(\prod_{p\in E}\sin^2 x_p-\prod_{p\in E}\sin^2 y_p\right)=0,
\]
using limiting angles. The bracket is positive. An empty block has determinant one, as does a one-dimensional block with unit diagonal. Thus $n-2m\ge2$.

\subhead{Balancing the determinants with a single pair}
Let $E$ be a matching of $m$ edges contained in a set of $n-2$ indices. Distinguish one edge $p_0$. Choose $\ep>0$ so small that $2\ep^2<1$ and $2\ep^2<\cos x_p+\cos y_p$ on every edge. For $\theta=x,y$ put
\[
 g_{\theta,p}=1+\cos\theta_p-2\ep^2,\quad
 D_\theta=\prod_{p\in E}(1-\cos\theta_p)g_{\theta,p},\quad
 u_\theta=2/g_{\theta,p_0}.
\]
Then $D_x>D_y>0$. The difference of corresponding factors equals
$(\cos y_p-\cos x_p)(\cos y_p+\cos x_p-2\ep^2)>0$.
Also $u_x>u_y>0$. Hence
\[
 t=\frac{D_x-D_y}{D_xu_x-D_yu_y},\qquad
 0<t<1/u_x<1,\qquad D_x(1-tu_x)=D_y(1-tu_y).
\]
Let $B_\theta$ have unit diagonal, the prescribed cosines on $E$, and $\ep^2$ at all other off-diagonal positions. Let $a$ indicate the two endpoints of $p_0$. Set
\[
 U=\begin{pmatrix}\ep\mathbf1^\tr\\ \sqrt t\,a^\tr\end{pmatrix},
 \qquad R_\theta=B_\theta-U^\tr U .
\]
The residual matrix is block diagonal. A pair block has eigenvalues $1-\cos\theta_p$ and $g_{\theta,p}$, with $2t$ subtracted from the latter only at $p_0$. All are positive. Every unused index contributes $1-\ep^2$. Thus
\[
 \det R_\theta=(1-\ep^2)^{n-2m-2}D_\theta(1-tu_\theta).
\]
Choose $C_\theta^\tr C_\theta=R_\theta$ and form
\[
 P=\begin{pmatrix}1&\sqrt{1-\ep^2}\\0&\ep\end{pmatrix},
 \qquad V_\theta=\begin{pmatrix}P&U\\0&C_\theta\end{pmatrix}.
\]
The absolute determinants agree. The lower-right Gram block is $B_\theta$ and the cross block $P^\tr U$ is strictly positive and common to both bases. The two auxiliary columns also make an acute angle.

As $\ep\downarrow0$, the cross block vanishes since $0<t<1$. The auxiliary Gram block tends to the all-ones matrix of order two. The other block splits into the prescribed pairs and isolated unit entries. Continuity of $I$ and cancellation of all common factors give the product in \eqref{eq:prod}. To obtain the cap bound take $x_p=\beta$ and send all $y_p$ to zero after taking this limit. This proves both assertions.
\end{proof}

For example, two changes first give the full product in dimension six. Two changes sharing a generator cannot approach it in any fixed dimension. The nonobtuse hypothesis is essential to the argument. For a single supplementary pair the two planar determinants already agree.

\section{The three-dimensional comparison}\label{sec:three}
Let $c,d$ denote the cosines with the common ray and $q=\cos x$ the varying cosine. Put $\delta=|\det V|$. We record how the classical triangle formula \cite{vo} follows from the same integral as the higher-dimensional bound. For $0\le c,d<1$ and $-1<q<1$,
\begin{equation}\label{eq:classical}
 4\pi\omega(V)=2\arctan\frac{\delta}{1+c+d+q},\qquad
 \delta^2=1-c^2-d^2-q^2+2cdq .
\end{equation}
The second identity is the Gram determinant. For the first, apply the sector substitution to the varying pair. At fixed $t$ put $A=c f_x(1-t)+d f_x(t)\ge0$. The remaining integral is
\[
 \int_0^\infty\!\!\int_0^\infty r e^{-(r^2+2Arz+z^2)}\,dr\,dz
 =\frac{\sqrt\pi}{4(1+A)} .
\]
Indeed, symmetry permits replacing $r$ by $(r+Az)/(1+A)$, after which the inner integral is elementary. All exchanges are justified by domination by a polynomial times a Gaussian. Thus $\omega=\delta(4\pi)^{-1}\int_0^1 L(x)/(1+A)\,dt$. Set $u=tx/2$ and
\[
 B=(1+c)\sin x\cos u+(d-c\cos x)\sin u
   =\sin x\cos u+c\sin(x-u)+d\sin u>0 .
\]
The identity $B^2+\delta^2\sin^2u=(1+c)\sin^2x(1+A)$ gives
\[
 \frac{d}{dt}\arctan\frac{\delta\sin u}{B}
   =\frac{\delta L(x)}{2(1+A)} .
\]
At $t=1$ we have $B=(1+c+d+q)\sin(x/2)$, proving \eqref{eq:classical}.

\begin{proof}[Proof of Theorem~\ref{three}]
\emph{Reduction to an ellipse.}
Let $c,d\ge0$ be the unchanged cosines and set $q_x=\cos x$, $q_y=\cos y$, $p=c+d$, $D=\Delta(V_x)$. Expanding the two Gram determinants and cancelling $q_y-q_x>0$ gives
\[
 q_x+q_y=2cd,\qquad D^2+p^2=(1+q_x)(1+q_y).
\]
Write $\alpha,\gamma$ for half the solid angles in steradians. Their ratio is the desired ratio. Equation~\eqref{eq:classical} gives
\[
 \alpha=\arctan\frac{D}{1+q_x+p},\quad \gamma=\arctan\frac{D}{1+q_y+p},\quad
 \alpha+\gamma=\frac\pi2-\arctan\frac pD .
\]
The last identity follows by addition, including the reciprocal-tangent case $p=0$. Put $r=\cos(x/2)$ and $s=\sin(x/2)$. Then
\[
 D^2+s^2p^2=4r^2s^2-r^2(c-d)^2\le4r^2s^2.
\]
\subhead{The endpoint bound}
Along any ray from the origin in the $(p,D)$ plane the sum $\alpha+\gamma$ is fixed, while $D/(2r^2+p)$ increases with distance. We can therefore bound $\alpha$ at the intersection of this ray with the ellipse. The intersection need not itself correspond to a basis. Write $p=2r\cos t$, $D=2rs\sin t$ there. It suffices to consider
\[
 F(t)=\arctan\frac{s\sin t}{r+\cos t},\qquad
 T(t)=\arctan(s\tan t),\qquad 0\le t\le\pi/2,
\]
where $T(\pi/2)=\pi/2$. These represent the boundary value of $\alpha$ and the unchanged sum $\alpha+\gamma$. Differentiation gives
\[
 F'(t)=\frac{s}{1+r\cos t},\qquad
 T'(t)=\frac{s}{s^2+r^2\cos^2 t}.
\]
Let $k=\max\{1/r,x/(\pi-x)\}$ and $H=(1+k)F-kT$. Then $H(0)=0$ and $H(\pi/2)\le0$ since $F(\pi/2)=x/2$. In the open interval, $H'$ has the sign of
\[
 P(z)=(1+k)(s^2+r^2z^2)-k(1+rz),\qquad z=\cos t .
\]
This quadratic is convex and $P(1)=1-kr\le0$. If $H$ were positive anywhere, the mean value theorem would give $t_1<t_2$ with $H'(t_1)>0>H'(t_2)$. But $\cos t_1$ lies between $\cos t_2$ and $1$, where convexity forces $P(\cos t_1)\le0$. Hence $(1+k)\alpha\le k(\alpha+\gamma)$ and $\alpha/\gamma\le k$. Both candidates increase with $x$, giving the bound at $\beta$.

\subhead{Sharpness}
For the first branch use the family of \cite{hong}. Take $r=\cos(\beta/2)$, $s=\sin(\beta/2)$. Use common columns $(1,0,0),(r,s,0)$ and respective last columns
\[
 \left(r,\ \pm s\frac{1-h^2}{1+h^2},\ \frac{2sh}{1+h^2}\right),
 \quad 0<h<1 .
\]
The smaller cosine exceeds $\cos\beta$ by $2s^2h^2/(1+h^2)$. The two half-area tangents are $(1-r)h/(r+h^2)$ and $(1-r)h/(1+rh^2)$, so the angle ratio tends to $1/r$ as $h\downarrow0$. For $\beta>\pi/2$ take $c=d=0$, $x=\beta$ and $y=\pi-\beta$. The determinants agree and the ratio equals $\beta/(\pi-\beta)$ exactly.

For the strict version take $0<a<1$, $s_a=\sqrt{1-a^2}$ and use the columns
\[
 (1,0,0),\quad (a,s_a,0),\quad
 (a,\pm s_a\cos\beta,s_a\sin\beta).
\]
Both common cosines are $a$ and both determinants are $(1-a^2)\sin\beta$. For $\beta>\pi/2$ the smaller varying cosine is $a^2+(1-a^2)\cos\beta>\cos\beta$, so $x<\beta$. As $a\downarrow0$, \eqref{eq:classical} gives the same limiting ratio. The first family already satisfies the strict conditions.

\subhead{Crossover and dimension jump}
Put $w=(\pi-\beta)/2$. The inequality $\sec(\beta/2)\ge\beta/(\pi-\beta)$ is equivalent to $L(w)\ge\beta/2$. The left side decreases strictly while the right side increases, with equality at $\beta=2\pi/3$. Finally,
\[
 \frac{L(\beta)}{\sec(\beta/2)}=L(\beta/2)>1,\qquad
 \frac{L(\beta)}{\beta/(\pi-\beta)}=L(\pi-\beta)>1 .
\]
The two identities give the strict increase in dimension four.
\end{proof}

\section{Comparison with earlier work}
Nguyen \cite[eq.~(2.2)]{nguyen} uses the integral of Hajja and Walker \cite{hw} to bound individual solid angles of Minkowski-reduced bases in ranks three and four. The nearly parallel auxiliary generators in Section~\ref{sec:sharp} preclude reduction, since their difference eventually has length less than one.

Li and Shao \cite[Theorem~2.2]{li} compare Gaussian probabilities under ordered nonnegative correlations. Here the covariance is $\tfrac12G^{-1}$. Inverting $G$ can change many correlations and make them negative, even when every Gram entry is positive.

Kabluchko and Zaporozhets \cite[Proposition~5.1]{kz} give the Gaussian identity \eqref{eq:integral} after rescaling. Schange \cite[Lemma~3.2]{sch} recalls this identity and in Theorem~3.1 expresses a single angle by a $p$-dimensional integral when the Gram matrix is a rank-at-most-$p$ perturbation of the identity. Here the \emph{difference} of the Gram matrices has rank two. The individual unit-column Gram matrices need not be rank-two perturbations of the identity. Theorem~\ref{th:main} compares their integrals directly.

The Schl\"afli formula describes variations of spherical simplex volume through its dihedral angles~\cite{rs}. Here the fixed data are spherical edge lengths, given by the entries of $G$. The cosines of interior dihedral angles involve the negatives of the normalized off-diagonal entries of $G^{-1}$, so changing one generator angle can affect many dihedral angles.

The planar factor $L$ and the triangle formula are classical. Among the sources examined we found no prior determination of the two-branch optimum with threshold $2\pi/3$ or of the matching and minimum-dimension criterion in Theorem~\ref{th:prod}. The determinant constraint is essential to this latter question. Without it, separate plane sectors realize the product on $2m$ coordinates.

\newpage
\section*{Formal verification}
\begin{center}\small\ttfamily\detokenize{Sharp_Solid-Angle_Ratios_for_Simplicial_Cones_Lean.zip}\end{center}
\noindent The accompanying archive is deposited with this paper under \href{https://doi.org/10.5281/zenodo.25693413}{10.5281/zenodo.25693413}. It contains the Lean~4.37.1 sources, Mathlib revision, dependency audit and replay instructions. The definition \tm{Sector.omega} uses normalized spherical surface measure. The files derive \eqref{eq:integral} and \eqref{eq:classical} from that definition. In the table the default namespace is \tm{Sector}.
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}\toprule
Result & Lean declarations\\ \midrule
Sector and strict lower comparisons & \tm{weighted\_bound}, \tm{strictLower}\\
Prescribed pair and cap & \tm{unrestricted\_fixed\_sup}, \tm{inclusive\_sup}\\
Three-dimensional formula and optimum & \tm{Wide.sphereWide}, \tm{Wide.allCaps}\\
Strict cap and acute common angles & \tm{Wide.perturbed}, \tm{Wide.strictCaps}\\
Transition and strict increase & \tm{Wide.crossover}, \tm{Wide.jumpAll}\\
Product and equality condition & \tm{bands}, \tm{isolated}, \tm{full\_eq}\\
Necessity, including varying graphs & \tm{minimum}, \tm{variableMinimum}\\
Matched construction and limiting ratio & \tm{bothFactors}, \tm{approachPairs}\\
Exact dimension criteria & \tm{fixedMinimum}, \tm{capMinimum}\\
\bottomrule\end{tabular}
\end{center}
The last two criteria use a fixed orientation for each unordered pair and require positive unchanged inner products in the witnesses. Necessity allows zeros. The audit covers 275 named results, including supporting lemmas. Literature comparisons and numerical diagnostics are separate from the formal proofs.

\section*{Use of AI tools}
The author directed the research. Claude supplied a construction removing the restriction $x+y<\pi$, suggested sharing an auxiliary plane and proposed the two-branch formula from numerical evidence. Gemini reviewed the prescribed-angle argument and the exposition. OpenAI tools assisted with proof development, Lean formalization, tests, literature searches and drafting.

\end{document}